\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}
\newcommand{\Q}{\mathbb Q}
\title{Optimal-Size Symmetric Linear IPS Refutations of CFI Equations and the Pigeonhole Principle}
\author{Hsi-Che Zhou\\\small Manuscript for independent review}
\date{December 23, 2026}
\begin{document}\maketitle
\begin{abstract}
We construct explicit symmetric linear Ideal Proof System (IPS) refutations of the Cai--F\"urer--Immerman (CFI) equations over $\mathbb F_2$ with $\Theta(N)$ gates and wires, even with binary fan-in, for connected cubic base graphs on $N$ vertices. This improves the exponential upper bound in Theorem 16 of Dawar, Gr\"adel, Kullmann and Pago (MFCS 2025). We also give a symmetric linear refutation of the rational pigeonhole system with $n+1$ pigeons and $n$ holes using $O(n^2)$ internal arithmetic gates and $\Theta(n^3)$ total gates. Both bounds are optimal under total-gate counting, including inputs, even against unrestricted IPS. The constructions use formal polynomial identities and preserve circuit automorphisms. A 2025 workshop report already announces a polynomial PHP bound; we do not claim priority for that bound or for either explicit construction.
\end{abstract}
\section{Introduction}
The Ideal Proof System (IPS) represents ideal membership by arithmetic circuits \cite{GP}. Its symmetric variant, introduced in \cite{DGKP}, requires permutations of the underlying instance to extend to automorphisms of the proof circuit. For the pigeonhole principle, Theorem 20 of \cite{DGKP} gives an $O(n3^n)$ upper bound over $\Q$ and Section 6.3 asks for the complexity of symmetric refutations. That construction uses sums of permanents. We instead exploit the aggregate occupancy of each hole. A subsequent workshop presentation by the same authors \cite{slides} announces a polynomial PHP bound without specifying its exponent in the summary table. We therefore make no novelty claim for polynomial PHP size alone. Our first result concerns Definition 19 of \cite{DGKP}. Our second concerns Definition 14 and the edge-flip group, improving the exponential bound in Theorem 16 of the April 2025 preprint.
\section{Model and main result}
Write $[m]=\{1,\ldots,m\}$. For $n\geq1$, let $X=(x_{ij})_{i\in[n+1],j\in[n]}$. The axioms are
\begin{align*}
r_i&=\sum_j x_{ij}-1, & b_{ij}&=x_{ij}^2-x_{ij},\\
c_{\{i,h\},j}&=x_{ij}x_{hj} &&(i\ne h).
\end{align*}
Collision axioms are indexed by unordered pairs because the original system is a set of polynomials. If ordered duplicates are retained instead, replace twice the unordered sum below by the ordered sum. Let $Y,W,Z$ denote the corresponding fresh placeholder variables. A linear IPS certificate is a polynomial $C(X,Y,W,Z)$ linear in the placeholders, with $C(X,0,0,0)=0$ and $C(X,r,b,c)=1$ as formal identities. We use the unbounded fan-in addition and multiplication DAG model of \cite[Definition 1]{DGKP}, counting all gates including inputs. The group $G=S_{n+1}\times S_n$ acts by row and column permutations and the induced permutations of axioms.
\begin{theorem}
For every $n\geq1$, the above pigeonhole system over $\Q$ has minimum symmetric linear IPS gate complexity $\Theta(n^3)$. The same asymptotic bound holds for unrestricted IPS.
\end{theorem}
\section{A formal certificate}
Put $s_j=\sum_i x_{ij}$, $S=\sum_j s_j$, $R=S-(n+1)$ and $q_j=s_j^2-s_j$. Direct expansion gives
\begin{equation}\label{lift}
 R=\sum_i r_i,\qquad q_j=\sum_i b_{ij}+2\sum_{i<h}c_{\{i,h\},j}.
\end{equation}
All identities below hold in the polynomial ring, without Boolean reduction. Write $e_k$ for the elementary symmetric polynomial of degree $k$ in $s_1,\ldots,s_n$, and $e_k^{(j)}$ for its counterpart omitting $s_j$. Set $e_0=e_0^{(j)}=1$ and $e_{n+1}=0$.
\begin{lemma}
For $1\leq k\leq n$,
\begin{equation}\label{rec}
(S-k)e_k=(k+1)e_{k+1}+\sum_j q_j e_{k-1}^{(j)}.
\end{equation}
\end{lemma}
\begin{proof}
In $Se_k$, multiplying a squarefree monomial by a variable outside its support contributes $(k+1)e_{k+1}$; multiplying by a variable in its support contributes $\sum_j s_j^2e_{k-1}^{(j)}$. Also $ke_k=\sum_j s_je_{k-1}^{(j)}$. Subtraction proves the claim.
\end{proof}
Set $a_k=k!(n-k)!/(n+1)!$ for $1\leq k\leq n$, and define
\[
 A=\sum_{k=1}^n a_ke_k,\qquad B_j=\sum_{k=1}^n a_ke_{k-1}^{(j)}.
\]
Substitute $S=R+n+1$ into \eqref{rec}, multiply by $a_k$, and sum over $k$. For $2\leq k\leq n$, $a_k(n+1-k)=ka_{k-1}$, so all intermediate terms cancel. The surviving term is $na_1e_1=S/(n+1)$, yielding
\[
 \frac{S}{n+1}=\sum_j q_jB_j-RA.
\]
Since $S/(n+1)=1+R/(n+1)$, we obtain the formal identity
\begin{equation}\label{cert}
 1=-\left(A+\frac1{n+1}\right)R+\sum_j B_jq_j.
\end{equation}
Using \eqref{lift}, the desired certificate is
\begin{equation}\label{ips}
\begin{split}
 C={}&-\left(A+\frac1{n+1}\right)\sum_i y_i\\
 &+\sum_j B_j\left(\sum_i w_{ij}+2\sum_{i<h}z_{\{i,h\},j}\right).
\end{split}
\end{equation}
It is linear in the placeholders, vanishes when they are zero, and becomes $1$ when they are replaced by the original axioms.
\section{Circuit construction and symmetry}
To compute the coefficients, use power sums $p_r=\sum_j s_j^r$ and Newton's identities
\[
 e_k=\frac1k\sum_{r=1}^k(-1)^{r-1}e_{k-r}p_r,
 \qquad e_k^{(j)}=e_k-s_je_{k-1}^{(j)}.
\]
Only $1\leq r,k\leq n$ and $0\leq k\leq n-1$ in the deleted-variable recurrence are needed. All divisions are by nonzero rational constants, not by input polynomials. Compute powers sequentially, with a unary copy gate when a product would otherwise require the same predecessor twice. All signed or scaled terms are implemented using rational constant gates and multiplication.

The following gate families give an explicit DAG construction. Each recurrence uses only earlier degrees. The final expression is implemented by separate sum gates for each placeholder family, multiplication gates for the indicated coefficients, and one output sum.
\begin{center}\begin{tabular}{lc}\toprule
Gate family & Number of gates\\\midrule
Original inputs and placeholders & $O(n^3)$\\
Column sums, powers and power sums & $O(n^2)$\\
Newton recurrence, including scaled summands & $O(n^2)$\\
Deleted-variable recurrence & $O(n^2)$\\
Weighted sums $A,B_j$ & $O(n^2)$\\
Placeholder aggregation and output & $O(n)$\\\bottomrule
\end{tabular}\end{center}
Thus the total gate count is $O(n^3)$. The internal computation uses only $O(n^2)$ gates. Unused gates, if any, may be removed by retaining precisely the ancestors of the output.

For clarity, symmetry is a property of the DAG, not merely its output polynomial. Index every gate by its operation role and the indices in the recurrences. For $(\pi,\sigma)\in G$, send input gates to the corresponding permuted variables; send each column-indexed gate to the gate of the same role with $j$ replaced by $\sigma(j)$; fix degree indices and gates without row or column indices. Rational constant gates can be shared by value, or copied equivariantly by role. In particular, the gates for $p_r,e_k,A$ are fixed, while those for $s_j,e_k^{(j)},B_j$ are permuted by $\sigma$. The placeholder sums have exactly the corresponding permuted predecessor sets, including unordered collision pairs. Every recurrence wire and operation label is preserved. The output is fixed. The inverse permutation gives the inverse gate map, so this is a DAG automorphism. Ancestor pruning preserves the action. This proves the upper bound.
\section{Matching lower bound}
Fix a collision axiom $c_{\{i,h\},j}$. Assign pigeons $i,h$ to hole $j$ and bijectively assign the remaining $n-1$ pigeons to the remaining $n-1$ holes. Set exactly the corresponding entries of $X$ to one and all others to zero. Every axiom except the chosen collision vanishes, and that collision evaluates to one.

Suppose an IPS circuit does not contain an input gate labelled by the placeholder of this collision. At the assignment just constructed, evaluating the circuit with the axiom values then gives exactly the same result as evaluating with all placeholders zero. The two defining IPS identities require these results to be one and zero respectively, a contradiction. Consequently every collision placeholder must occur as an input label, even for unrestricted, nonlinear IPS. There are $n\binom{n+1}{2}=\Theta(n^3)$ distinct collision placeholders. Each requires at least one input gate. Together with the upper bound this proves the theorem.

This lower bound is an input-size bound, not a superlinear lower bound on internal computation. If ordered duplicate collision axioms are used, at least one placeholder per unordered pair must occur, giving the same asymptotic conclusion. We measure actual gate count as in Definition 1 of \cite{DGKP}. Section 3.2 of that paper prints a minimum with instance size while describing a lower floor (a maximum); either convention gives the same cubic asymptotic bound here, since the instance size is itself cubic.
\section{Relation to existing subset-sum refutations}
Theorem 18 of \cite{DGKP} already supplies polynomial-size symmetric linear IPS refutations of the Boolean subset-sum system $\sum_j z_j-(n+1)=0$, $z_j^2-z_j=0$ over $\Q$. Equation \eqref{lift} gives a second proof of a polynomial upper bound: substitute $z_j=s_j$ into that circuit and replace its axiom placeholders by the corresponding linear combinations of original placeholders. Row permutations preserve these aggregation gates, and column permutations act through the original subset-sum symmetry. This preserves both certificate identities and linearity. The direct construction above makes the cubic gate bound explicit without relying on the quantitative details of that theorem.

The result rules out superpolynomial size lower bounds for this particular rational symmetric linear IPS family. It does not give a superlinear-in-input-size lower bound for general IPS or imply a separation of complexity classes. No finite-field claim is made. The aggregation is a polynomial substitution inside the original certificate, not an assumption that intermediate assignments satisfy any of the axioms.
\section{Linear-size refutations of the CFI equations}
Let $G=(V,E)$ be a connected simple cubic graph, $N=|V|$, $m=|E|=3N/2$, and $u\in V$. Work over $\mathbb F_2$. Set $a_u=1$ and $a_v=0$ for $v\ne u$. For each vertex $v$ with incident edges $e,f,g$, Definition 14 of \cite{DGKP} gives the axioms
\begin{align*}
 F_{v,ijk}&=x_i^e+x_j^f+x_k^g+i+j+k+a_v,\\
 L_e&=x_0^e+x_1^e+1,\\
 B_{e,i}&=(x_i^e)^2+x_i^e,
\end{align*}
where $i,j,k\in\mathbb F_2$. The group $\Gamma$ consists of $\pi\in\mathbb F_2^E$ satisfying $\sum_{e\in E(v)}\pi_e=0$ for each $v$, acting by $x_i^e\mapsto x_{i+\pi_e}^e$ and the induced permutation of axioms. In particular, each edge is fixed as an index. No additional base-graph automorphism symmetry is asserted.
\begin{theorem}
The unsatisfiable CFI system above has a $\Gamma$-symmetric linear IPS refutation with $O(N)$ gates and wires, even with binary gates. Every IPS refutation of this system has $\Omega(N)$ gates and wires.
\end{theorem}
\begin{proof}
Define invariant edge sums $s_e=x_0^e+x_1^e$, their product $P=\prod_{e\in E}s_e$, and $M_v=\prod_{h\notin E(v)}s_h$. Put
\[
 t_e=\sum_{i\in\mathbb F_2}x_i^e(x_i^e+i),\qquad
 Q_v=\sum_{i,j,k\in\mathbb F_2}x_i^ex_j^fx_k^gF_{v,ijk}.
\]
Distributing the products in the polynomial ring gives
\[
 Q_v=t_es_fs_g+s_et_fs_g+s_es_ft_g+a_vs_es_fs_g.
\]
Consequently
\[
 M_vQ_v=\sum_{e\in E(v)}t_e\prod_{h\ne e}s_h+a_vP.
\]
Each edge has two endpoints, and $\sum_v a_v=1$. In characteristic two, summing over vertices therefore yields
\begin{equation}\label{cfi-main}
 \sum_{v\in V}M_vQ_v=P.
\end{equation}
Choose any fixed ordering $e_1,\ldots,e_m$ of the edges. The elementary telescoping identity gives
\begin{equation}\label{cfi-tel}
 1+P=\sum_{r=1}^m L_{e_r}\prod_{j<r}s_{e_j}.
\end{equation}
Let $y_{v,ijk},z_e,w_{e,i}$ denote placeholders for the three axiom families. Combining \eqref{cfi-main} and \eqref{cfi-tel} gives the certificate
\begin{equation}\label{cfi-cert}
\begin{split}
 C={}&\sum_{v\in V} M_v\sum_{i,j,k\in\mathbb F_2}
 x_i^ex_j^fx_k^g y_{v,ijk}\\
 &+\sum_{r=1}^m z_{e_r}\prod_{j<r}s_{e_j}.
\end{split}
\end{equation}
Empty products equal one. The Boolean axioms remain in the system and have zero coefficients. The expression is linear in all placeholders, vanishes when they are zero, and evaluates formally to one upon axiom substitution. No Boolean reduction or division is used.

For the circuit, compute each $s_e$ once and each $M_v$ with one unbounded fan-in product gate (or a constant for an empty product). At each vertex compute eight product gates indexed by $(i,j,k)$, a sum gate, and a multiplication by $M_v$. Compute the prefix products in \eqref{cfi-cert} sequentially and multiply them by the corresponding edge placeholders. A final sum completes the circuit. The input and internal gate counts are both $O(N)$. To achieve linear wire complexity, properly edge-color the graph with at most five colors by greedy coloring of its line graph, whose maximum degree is four. For each color class, choose a fixed order and compute all prefix and suffix products of the corresponding $s_e$. The product omitting any one edge is the product of the prefix preceding it and the suffix following it. All such products across the color classes cost $O(m)$ binary gates and wires. Each vertex meets at most one edge of each color. Thus $M_v$ is a product of at most five factors, each either a full color-class product or a product omitting one edge. Computing all $M_v$ costs $O(N)$ additional binary gates and wires. The final sum can also be implemented as a binary tree on the fixed vertex and edge indices. Within each vertex, the eight local terms can be summed by a binary tree indexed by the three bits: first pair terms differing in the last bit, then the second, then the first. Bit translations preserve this tree. All other local products have fixed factor roles, so binary implementation preserves symmetry.

Every edge flip fixes each $s_e$, each $M_v$, and every prefix product. At vertex $v$, the eight product gates are permuted by $(i,j,k)\mapsto(i+\pi_e,j+\pi_f,k+\pi_g)$, exactly as their input labels are permuted. The local sum and all subsequent aggregation gates are fixed. This defines a DAG automorphism preserving operation labels and the induced input action. The edge order does not break the specified symmetry, since the group fixes edge indices. For the lower bound, fix $v\in V$. The incidence map $\partial:\mathbb F_2^E\to\mathbb F_2^V$ has image the even-parity subspace: every edge column has even parity, and paths from a fixed root to other vertices span that subspace. Hence there exists $z$ with $\partial z=a+\mathbf e_v$. At $x_i^e=z_e+i$, every edge and Boolean axiom vanishes, and $F_{w,ijk}=\delta_{wv}$. Any IPS circuit must therefore use at least one placeholder from vertex $v$, since otherwise substitution of the axioms agrees with substitution of zero placeholders at this assignment. This holds for every vertex. The circuit has at least $N$ distinct placeholder inputs that reach its output, and hence at least $N$ wires. This proves the matching lower bounds.
\end{proof}
\paragraph{Bounded-degree extension.} For a connected simple graph of maximum degree $\Delta$, use the analogous vertex equations indexed by all bit assignments to incident edges, with odd total twist. The same expansion and incidence cancellation hold. Greedy edge coloring uses at most $2\Delta-1$ colors. The complement products cost $O(m+\Delta N)$ gates and wires, and the local products cost $O(\sum_v (1+\deg(v))2^{\deg(v)})$ with binary gates. A bit-indexed binary sum tree is invariant under translations. Thus for fixed $\Delta$ the entire construction remains linear in $N$. This extension concerns the explicitly described edge-flip encoding, not arbitrary graph-automorphism symmetry.
\section{Scope and consequences}
\paragraph{Comparison of proof systems.} Let $L_1,L_2,L_3,L_4$ denote the minimum total gate counts for unrestricted IPS, linear IPS, symmetric IPS, and symmetric linear IPS, respectively, for the specified instance and group. The lower bounds above apply to $L_1$, and the constructions bound $L_4$ from above. Since $L_1\leq L_2\leq L_4$ and $L_1\leq L_3\leq L_4$, all four quantities are $\Theta(N)$ for CFI and $\Theta(n^3)$ for PHP. These comparisons concern total size only, not depth, degree, or internal gate optimality.

The two constructions use different algebraic mechanisms: rational elementary-symmetric recurrences for PHP, and characteristic-two cancellation of incidence contributions for CFI. In the latter, invariant edge sums serve as common-denominator factors for local weights; the telescoping identity removes the product using the edge axioms. The explicit proof does not require localization. The CFI result rules out the proposed exponential separation on the particular equation family and group in Definition 14, not a separation between the proof systems on other families. Neither result establishes a superpolynomial lower bound or resolves $\mathsf P$ versus $\mathsf{NP}$.

The workshop report \cite{slides} retains an exponential CFI linear upper bound while announcing a polynomial PHP bound. The April 2025 version of \cite{DGKP} explicitly poses both questions. The published article and the workshop summary table (slide 16) were checked against their online versions. A comprehensive search for subsequent solutions and independent peer review are still required. In particular, we do not claim priority for either construction.
\paragraph{Review status and AI assistance.} This manuscript is a candidate research result developed through iterative discussions with ChatGPT, which contributed substantially to the derivation, checking and drafting. The mathematical argument is supplied in full for independent verification. Priority relative to subsequent literature has not been established; no external referee or original author has yet verified the manuscript. Author attribution and disclosure should be confirmed before submission.

\end{document}